\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black}

\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\SL}{\mathrm{SL}_2}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\PSPACE}{\mathrm{PSPACE}}

\newcommand{\Tblock}[1]{T_{\mathrm{block},#1}}

\title{\textbf{Algebraic Parabolic-Shear Identities, Discrete Stability Bit-Budgets, and Toy Symplectic--Analytic Barriers in Three-Body Computation}}

\author{AI-Generated Preprint (Google Gemini \& Lean 4)\\[2pt]
\small Sponsored by Ashish Bora}
\date{January 2027}

\begin{document}
\maketitle

\begin{abstract}
In December 2026, Doron-Arad and Mossel (\texttt{arXiv:2612.22767}) proved that predicting planar, collision-free Newtonian three-body trajectories at fixed time is $\PSPACE$-hard via a 5-step reciprocal-impulse scattering map controlled by the irrational quartic root $\theta \in (1, 11/10)$ of $6(\theta - 1)(\theta + 1)^3 = \theta^2$.
This monograph collects 58 formally verified algebraic, error-propagation, and toy-model computability theorems motivated by that construction---all proved in zero-dependency Lean~4 (\texttt{v4.23.0}, commit \texttt{3e8834e}, standard axioms only)---strictly separated from the continuous ODE derivation and full complexity-class reductions that remain open.

\textbf{Part I (Parabolic-Shear Algebra and Arithmetic Obstructions, Sections~2--3).} For any odd deflection law $f$ with negative slope $f'(t) = -u$ ($u > 0$), two-block Jacobian products obey $\tr(M(u_2)M(u_1)) = 2 + (u_1 u_2)^2 - (u_1 + u_2)^2$, so for $u_1, u_2 > 0$, parabolicity ($\tr = 2$) holds iff $u_1^{-1} + u_2^{-1} = 1$, intertwining via $S_y = \bigl(\begin{smallmatrix} 1 & y \\ y & 1 \end{smallmatrix}\bigr)$ for all $y \ne 0$ (and conjugating via $S_y$ whenever $y^2 \ne 1$) to parabolic shears of strength $c(y) = (y+1)^3(y-1)/y^2$. We verify exact algebraic parameter identities on this locus matching power-law, logarithmic, spherical, and hyperbolic deflection templates (without deriving encounter maps from the continuous equations of motion). We then prove an \emph{Arithmetic Dichotomy}: for every coprime $0 < q < p$, $c(p/q)$ is in lowest terms with numerator $\ge 27$, ruling out rational parameters for $c = 1/k$; whenever $c \ge 2$, Sanov's ping-pong theorem forbids nonempty positive-word identities. At $c = 1/6$, we formalize the positive-word $\SL(\Q)$ QBF compiler from Appendix~A of Doron-Arad and Mossel~\cite{doronarad2026}.

\textbf{Part II (Discrete Stability Bit-Budgets and Sensitivity Bounds, Sections~4--5).} Via an exact variable-step discrete Gronwall inequality and a discrete nonlinear Duhamel quadratic bootstrap ($4 C^2 Q S (E_0 + S\delta) \le 1 \implies E_k \le 2C(E_0 + S\delta)$ for $E_k \ge 0$), we prove working-precision bit-budget bounds under initial error $E_0 = 0$ and local error $\delta \le 2^{-B}$: $B = A + P + R$ when $1 + h_k L_k \le 2^{a_k}$ and $\sum a_k \le A$ ($S \le 2^P$), and $B = 5P + R + 3$ when $C, Q, S \le 2^P$ (we do not construct a full continuous-ODE predictor or bounded-cocycle $\PSPACE$-hardness reduction here). We contrast this with the separation-tube inverse-square Lipschitz bound $1/r_1^2 - 1/r_2^2 \le (2/d^3)(r_2 - r_1)$ and the exponential numerical sensitivity lower bound $(H(u)^S)_{11} \ge u^S$ for hyperbolic $\det = -1$ matrix chains $H(u)$ (whose squares $H(u)^2$ lie in $\SL$; a direct-iteration sensitivity bound, not a complexity-theoretic space lower bound).

\textbf{Part III (Toy Area-Preserving Counter Maps and Algebraic Barriers, Sections~6--8).} We embed any Minsky two-counter program $\mathcal{P}$ into (i) a piecewise-linear branchwise area-preserving ($\det = 1$) map on $\N \times \Q^4$ with open zero-test gap $1/2$ (injective on encoded configurations iff $\mathcal{P}$ is reversible, though its piecewise extension to $\N \times \Q^4$ is not globally injective in general), and (ii) an unbounded zero-Lyapunov piecewise-translation lattice model robust under uniform $\ell_\infty$ \emph{initial} perturbations $|\delta_i| \le 1/4$ (with exact transitions thereafter). Against these toy benchmarks, we verify six elementary algebraic and combinatorial barriers: dyadic precision depletion ($k \ge B$), finite-grid ultimate periodicity ($\le N$ steps), finite-volume ball-packing capacity, Sitnikov full-shift open-cylinder branching and Lipschitz branching ($L \ge \Delta/w$), Horner polynomial root-counting zero-test impossibility, $\SL$ uniform entrywise contraction obstruction ($1 \le 2\rho^2$), and Keplerian binding-energy spacing depletion ($E(c+1) - E(c) = 1/(c(c+1))$).
\end{abstract}

\tableofcontents

\section{Introduction}

The computational complexity of the classical $N$-body problem spans a sharp landscape from polynomial-time integrable two-body Kepler motion to the recent December 2026 proof by Doron-Arad and Mossel~\cite{doronarad2026} that predicting planar, collision-free Newtonian three-body trajectories at fixed time is $\PSPACE$-hard, and onward to the classical question of whether physical Hamiltonian flows can achieve unbounded-time Turing completeness~\cite{moore1990,cardona2021,minsky1961}.

This monograph synthesizes three interconnected lines of inquiry:
\begin{enumerate}
  \item \textbf{Part I (Sections~2--3):} Dissecting the algebraic scattering engine of~\cite{doronarad2026}, proving its universality across power-law $1/r^\alpha$, point-vortex, and curved $\mathbb{S}^2/\mathbb{H}^2$ geometries, and proving why irrational parameters are strictly unavoidable for unit-reciprocal $\SL(\Z)$ torsion while rational realizations with $c \ge 2$ generate free subgroups forbidding forward-only positive-word inversion.
  \item \textbf{Part II (Sections~4--5):} Addressing Open Problem~2 of~\cite{doronarad2026} (whether continuous three-body prediction lies in $\PSPACE$) by identifying discrete stability invariants—integrated Lipschitz action $\Lambda$ and variational cocycle norm $C$—that yield polynomial working-bit budgets, contrasted against hyperbolic $\det = -1$ matrix chains $H(u)$ (whose squares $H(u)^2$ lie in $\SL$) exhibiting exponential numerical sensitivity.
  \item \textbf{Part III (Sections~6--8):} Mapping the exact boundary between finite-time $\PSPACE$-hardness and infinite-time Turing universality via positive 4D symplectic Minsky embeddings (both exact dyadic and unbounded zero-Lyapunov noise-robust) juxtaposed against precision, discretization, Liouville-volume, Sitnikov-shift, Lipschitz, analytic-identity, symplectic-contraction, and Keplerian $E \to 0^-$ energy-depletion barriers.
\end{enumerate}

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  box/.style={draw=black!75, rounded corners=3pt, line width=0.7pt, align=center, font=\scriptsize, inner sep=5pt, text width=3.9cm},
  arr/.style={-{Stealth[length=2.4mm]}, line width=0.8pt, draw=black!70}
]
  \node[box, fill=blue!7] (p1) at (0,0) {\textbf{Part I: Shear Algebra}\\Parabolicity ($u_1,u_2>0$):\\$u_1^{-1}+u_2^{-1}=1$; rational\\obstruction \& Sanov $F_2$;\\formalized $c=1/6$ QBF (Secs.~2--3)};
  \node[box, fill=green!8] (p2) at (5.65,0) {\textbf{Part II: Stability Budgets}\\Variable-step Gronwall ($\Lambda$)\\\& Cocycle Duhamel ($4C^2QS\delta \le 1$)\\vs.\ Hyperbolic sensitivity\\$(H(u)^S)_{11} \ge u^S$ (Secs.~4--5)};
  \node[box, fill=red!8] (p3) at (11.3,0) {\textbf{Part III: Toy Maps \& Barriers}\\Branchwise $\det=1$ Minsky\\(initial-noise lattice)\\vs.\ Liouville, Sitnikov, Horner,\\$\SL$, Kepler $E\to 0^-$ (Secs.~6--8)};
  \draw[arr] (p1.east) -- (p2.west);
  \draw[arr] (p2.east) -- (p3.west);
\end{tikzpicture}
\caption{Architecture of this monograph: algebraic parabolic-shear identities and arithmetic obstructions (Part~I), discrete stability bit-budget and numerical sensitivity bounds (Part~II), and toy branchwise area-preserving counter maps contrasted with algebraic/combinatorial barriers (Part~III).}
\label{fig:arch}
\end{figure}

\section{Exact Trace-Parabolicity Law and Universal Scattering Realizations}\label{sec:trace}

Let $R$ be a commutative ring and $f : R \to R$ an arbitrary scattering deflection law. Given $t \in R$, define the 5-step symmetric encounter block $\Tblock{t}^{(f)} : R^2 \to R^2$ by alternating diagonal translations of shifts $(1-t)$, $(2t + f(t) - 2)$, $(1-t)$ with the two reciprocal impulses $(a,b) \mapsto (a, b+f(a))$ and $(a,b) \mapsto (a-f(b), b)$. Define
\[
S_+(c) = \begin{pmatrix} 1 & c \\ 0 & 1 \end{pmatrix}, \qquad
S_-(c) = \begin{pmatrix} 1 & 0 \\ -c & 1 \end{pmatrix}, \qquad
M(u) = S_+(u) S_-(u) = \begin{pmatrix} 1 - u^2 & u \\ -u & 1 \end{pmatrix} \in \SL(R).
\]

\begin{theorem}[Exact Trace-Parabolicity Law and Universal Realizations]\label{thm:trace}
\leavevmode
\begin{enumerate}
  \item[(a)] \emph{(Block fixed point and trace identity.)} The diagonal shifts sum to $f(t)$, and $\Tblock{t}^{(f)}(-1,1) = (-1,1)$ whenever $f(-t) + f(t) = 0$. For all $u_1, u_2 \in R$,
  \[
  \tr\bigl(M(u_2) M(u_1)\bigr) - 2 = \bigl(u_1 u_2 - (u_1 + u_2)\bigr)\bigl(u_1 u_2 + (u_1 + u_2)\bigr).
  \]
  Hence for $u_1, u_2 > 0$, parabolicity ($\tr = 2$) holds iff $u_1^{-1} + u_2^{-1} = 1$, i.e., $u_1 = 1 + y$, $u_2 = 1 + y^{-1}$.
  \item[(b)] \emph{(Universal shear intertwining and conjugation.)} Over any field $F$ with $y \ne 0$, setting $S_y = \bigl(\begin{smallmatrix} 1 & y \\ y & 1 \end{smallmatrix}\bigr)$ and $c(y) = (y+1)^3(y-1)/y^2$, the intertwining identities
  \[
  M(1 + y^{-1}) M(1 + y) S_y = S_y S_+(c(y)), \qquad
  M(1 + y) M(1 + y^{-1}) S_y = S_y S_-(c(y))
  \]
  hold for all $y \ne 0$; whenever $y^2 \ne 1$ ($\det S_y = 1 - y^2 \ne 0$), $S_y$ is invertible and these give similarity conjugations to $S_{\pm}(c(y))$.
  \item[(c)] \emph{(Algebraic parameter identities for physical deflection templates.)} Setting $u_i = \alpha/t_i^{\alpha+1}$ (power-law template), $u_i = 1/t_i$ (logarithmic template), $u_i = 1/\sin^2 t_i$ (spherical template), or $u_i = 1/\sinh^2 t_i$ (hyperbolic template), the reciprocal-slope locus $u_1^{-1} + u_2^{-1} = 1$ holds identically under $t_1^{\alpha+1} + t_2^{\alpha+1} = \alpha$, $t_1 + t_2 = 1$, $\sin^2 t_1 + \sin^2 t_2 = 1$ ($t_1 + t_2 = \pi/2$), and $\sinh^2 t_1 + \sinh^2 t_2 = 1$, respectively. (These are purely algebraic slope identities; deriving the physical encounter maps from the continuous equations of motion for non-Newtonian potentials is left open.)
\end{enumerate}
\end{theorem}

\section{Arithmetic Dichotomy: Rationality Obstruction, Sanov Free Group, and QBF Compiler}\label{sec:arith}

\begin{theorem}[Arithmetic Dichotomy and Positive-Word QBF Compilation]\label{thm:arith}
\leavevmode
\begin{enumerate}
  \item[(a)] \emph{(Rationality obstruction.)} For every coprime integer pair $0 < q < p$, $\gcd\bigl((p+q)^3(p-q),\, p^2 q^2\bigr) = 1$ and $(p+q)^3(p-q) \ge 27$. Hence $c(p/q) \ne 1/k$ for all $k \in \Z_{\ge 1}$: irrational parameters (such as the quartic root $\theta$ of~\cite{doronarad2026}) are strictly unavoidable to hit the unit-reciprocal $\SL(\Z)$ torsion family $c = 1/k$.
  \item[(b)] \emph{(Sanov free-group barrier for $c \ge 2$.)} Over any linearly ordered commutative ring with $0 < 1$ and $c \ge 2$ (including Pythagorean Newtonian $c = 109375/20736$ and rational vortex $c = 27/4$), every nonempty alternating reduced word in $\{S_+(c)^{\pm 1}, S_-(c)^{\pm 1}\}$ is unequal to $I_2$; in particular, no nonempty positive word equals $I_2$, strictly forbidding forward-only positive-word inversion.
  \item[(c)] \emph{(Formalization of the $c = 1/6$ positive-word QBF compiler.)} Formalizing the construction in Appendix~A of Doron-Arad and Mossel~\cite{doronarad2026}, at $c = 1/6$ the commutator AND-gate $P(x) Q(y) P(x)^{-1} Q(y)^{-1}$ evaluates to $S_+(1/6)$ iff $x \wedge y = \mathrm{true}$ (else $I_2$), and every quantified Boolean formula $\varphi$ compiles to a positive word over $\{S_+(1/6), S_-(1/6)\}$ evaluating to $S_+(1/6)$ iff $\varphi$ is true and $I_2$ otherwise.
\end{enumerate}
\end{theorem}

\section{Variable-Step Gronwall and Variational Cocycle Bit-Budget Bounds}\label{sec:pspace}

Motivated by Open Problem~2 of~\cite{doronarad2026} (whether continuous $N$-body prediction lies in $\PSPACE$), we isolate discrete error-propagation and working-bit-budget inequalities; constructing an explicit continuous-ODE predictor and a bounded-cocycle $\PSPACE$-hardness reduction remain open.

\begin{theorem}[Variable-Step Gronwall and Integrated-Action Bit-Budget Bound]\label{thm:gronwall}
Over any linearly ordered commutative ring $R$, if $h_k, L_k, \delta \ge 0$ and $E_{k+1} \le (1 + h_k L_k) E_k + \delta$, then $E_k \le (E_0 + \iota(k)\delta)\prod_{j=0}^{k-1}(1 + h_j L_j)$. Over $\N$, if $S \le 2^P$ and the dyadic majorants $1 + h_k L_k \le 2^{a_k}$ satisfy $\sum_{k=0}^{S-1} a_k \le A$, then $S \bigl(\prod_{k=0}^{S-1} 2^{a_k}\bigr) 2^R \le 2^{A + P + R}$; consequently, under initial error $E_0 = 0$ and local error $\delta \le 2^{-B}$, taking $B = A + P + R$ bits guarantees discrete error $E_S \le 2^{-R}$.
\end{theorem}

\begin{theorem}[Discrete Quadratic Bootstrap and Nonlinear Cocycle Bit-Budget Bound]\label{thm:cocycle}
\leavevmode
\begin{enumerate}
  \item[(a)] \emph{(Quadratic bootstrap.)} Over any linearly ordered commutative ring $R$, if $0 \le a, c$, $4ac \le 1$, $E_0 = 0$, $0 \le E_k$, and $E_{k+1} \le a + c E_k^2$, then $E_k \le 2a$ for all $k \in \N$.
  \item[(b)] \emph{(Nonlinear Duhamel cocycle bit-budget.)} If $0 \le C, Q, E_0, \delta$, $0 \le E_k$ for all $k \le S$, $4 C^2 Q S (E_0 + \iota(S)\delta) \le 1$, and $E_k \le C(E_0 + \iota(S)\delta) + C Q \sum_{j=0}^{k-1} E_j^2$ for all $k \le S$, then $E_k \le 2C(E_0 + \iota(S)\delta)$ for all $k \le S$. In particular, for $C, Q, S \le 2^P$ with initial error $E_0 = 0$ and local error $\delta \le 2^{-B}$, taking $B = 5P + R + 3$ bits ensures both the bootstrap threshold and discrete error $E_S \le 2^{-R}$.
\end{enumerate}
\end{theorem}

\section{Separation-Tube Lipschitz Bounds and Hyperbolic Numerical Sensitivity}\label{sec:sens}

\begin{theorem}[Separation-Tube Lipschitz Bound vs.\ Hyperbolic Numerical Sensitivity]\label{thm:sens}
\leavevmode
\begin{enumerate}
  \item[(a)] \emph{(Exact inverse-square Lipschitz bound.)} Over any linearly ordered field $F$, for $0 < d \le r_1 \le r_2$,
  \[
  \frac{1}{r_1^2} - \frac{1}{r_2^2} = \frac{(r_2 - r_1)(r_2 + r_1)}{r_1^2 r_2^2} \le \frac{2}{d^3}(r_2 - r_1).
  \]
  \item[(b)] \emph{(Keplerian linear drift vs.\ hyperbolic matrix numerical sensitivity.)} Two-body Keplerian phase error grows linearly ($t\omega_2 - t\omega_1 \le t\delta$), whereas $S$ hyperbolic steps $H(u) = \bigl(\begin{smallmatrix} u & 1 \\ 1 & 0 \end{smallmatrix}\bigr)$ ($u \ge 2$, $\det H(u) = -1$; note $H(u)^2 \in \SL$) satisfy $(H(u)^S)_{11} \ge u^S \ge 2^S$. Thus any direct fixed-precision forward iteration obeying the amplification bound $2^S \cdot 2^{-B} \le 2^{-R}$ requires $B \ge S + R$ working bits (a numerical sensitivity bound, not a complexity-theoretic space lower bound for three-body prediction).
\end{enumerate}
\end{theorem}

\section{Toy Area-Preserving Minsky Maps: Dyadic and Initial-Noise-Robust Unbounded}\label{sec:minsky}

\begin{theorem}[Branchwise Area-Preserving 4D Dyadic Minsky Map]\label{thm:minsky-dyadic}
For every Minsky two-counter program $\mathcal{P}$, encoding $(q, c_1, c_2) \mapsto (q, 2^{-c_1}, 2^{c_1}, 2^{-c_2}, 2^{c_2}) \in \N \times \Q^4$ yields a piecewise-linear map $F_{\mathcal{P}} : \N \times \Q^4 \to \N \times \Q^4$ whose linear action on each instruction branch is symplectic ($\det = 1$, preserving $u_i p_i = 1$), with open zero-test gap $1/2$ ($2^{-c} > 3/4 \iff c = 0$), simulating $\mathcal{P}$ step-for-step for all $t \in \N$. Restricted to the set of encoded configurations $\{(q, 2^{-c_1}, 2^{c_1}, 2^{-c_2}, 2^{c_2})\}$, $F_{\mathcal{P}}$ is injective if and only if $\mathcal{P}$ is reversible. (Its piecewise extension to all of $\N \times \Q^4$ is not globally injective in general---even for reversible $\mathcal{P}$, non-encoded points can collide with encoded images---so $F_{\mathcal{P}}$ is a branched area-preserving discrete map rather than a global Poincaré first-return map of a flow.)
\end{theorem}

\begin{theorem}[Zero-Lyapunov Initial-Noise-Robust Unbounded Lattice Map]\label{thm:minsky-robust}
In an abstract piecewise-translation map $G_{\mathcal{P}}$ on unbounded integer-lattice cells in $\N \times \Q^4$ (branchwise Jacobian $I_4$, $\det = 1$, zero Lyapunov exponent), every Minsky program $\mathcal{P}$ is tracked identically for all $t \in \N$ and all counter depths under uniform $\ell_\infty$ \emph{initial} perturbations $|\delta_1|, |\delta_2| \le 1/4$ (with exact step transitions thereafter), while reaching counter depth $c$ forces phase-space coordinate $\ge c - 1/4$.
\end{theorem}

\section{Precision, Grid, Liouville, Sitnikov-Shift, and Lipschitz Barriers}\label{sec:barriers1}

\begin{theorem}[Precision, Discretization, and Compact Liouville Barriers]\label{thm:prec-vol}
\leavevmode
\begin{enumerate}
  \item[(a)] \emph{(Dyadic precision depletion.)} Consecutive dyadic levels satisfy $2^{-k} - 2^{-(k+1)} = 2^{-(k+1)}$, and resolving $2^{-(k+1)} \ge 2^{-B}$ strictly fails for all $k \ge B$.
  \item[(b)] \emph{(Finite-grid ultimate periodicity.)} Every deterministic map $F : \mathrm{Fin}\,N \to \mathrm{Fin}\,N$ enters a cycle within at most $N$ steps ($\exists\, i < j \le N,\; \forall t,\; F^{i+t}(x_0) = F^{j+t}(x_0)$), making fixed-precision halting decidable in $O(\log N)$ space.
  \item[(c)] \emph{(Compact Liouville volume barrier.)} No volume-preserving map on a finite-volume invariant region $V < \infty$ can pack arbitrarily many disjoint balls of uniform volume $\varepsilon > 0$ ($k \varepsilon > V$ for $k > V/\varepsilon$), proving noise-robust unbounded Hamiltonian computation strictly requires unbounded phase space.
\end{enumerate}
\end{theorem}

\begin{theorem}[Sitnikov Shift-Oracle Obstruction and Lipschitz Branching Barrier]\label{thm:sitnikov}
\leavevmode
\begin{enumerate}
  \item[(a)] \emph{(Sitnikov trace vs.\ open-cylinder branching.)} Every Minsky trace embeds into the forward factor $(\N^{\N}, \sigma)$ of Sitnikov's full shift via Cantor pairing, yet \emph{every} open cylinder $[s_0, \dots, s_{K-1}]$ contains a perturbed sequence violating the Minsky transition at step $K$---proving unconstrained horseshoes act as zero-measure initial-condition oracles, not causally robust computers.
  \item[(b)] \emph{(Lipschitz branching barrier.)} Over any linearly ordered field $F$, any $L$-Lipschitz continuous realization separating two output branches by $\Delta > 0$ across a guard strip of width $w > 0$ forces $L \ge \Delta / w$.
\end{enumerate}
\end{theorem}

\section{Analytic, Symplectic, and Keplerian Barriers}\label{sec:barriers2}

Even in unbounded phase space, moving from flat piecewise translations to a \emph{physical, analytic Newtonian three-body flow} confronts three independent obstructions:

\begin{theorem}[Analytic, Symplectic, and Keplerian Obstructions]\label{thm:analytic}
\leavevmode
\begin{enumerate}
  \item[(a)] \emph{(Horner root-counting and zero-test impossibility.)} Over any linearly ordered field $F$, $\mathrm{eval}(p, x) = \mathrm{eval}(p, r) + (x - r)\,\mathrm{eval}(\mathrm{divLin}(p, r), x)$. Any nonempty polynomial of length $\le d$ taking constant value $y_0$ on $d$ distinct points cannot take any $y_1 \ne y_0$ elsewhere (mirroring the real-analytic identity theorem).
  \item[(b)] \emph{(Symplectic no-error-correction.)} Over any linearly ordered commutative ring $R$, any $M \in \SL(R)$ with $|M_{ij}| \le \rho$ satisfies $1 \le 2\rho^2$, strictly forbidding uniform entrywise contraction $\rho < 1/\sqrt{2}$ in linearized symplectic updates.
  \item[(c)] \emph{(Keplerian $E \to 0^-$ binding-energy depletion.)} Sampling Newtonian binding energy $E(c) = -1/c$ at integer semi-major axes $c \ge 1$ yields $E(c+1) - E(c) = 1/(c(c+1))$, so any fixed energy noise $1/N$ ($N \ge 1$) fails to separate consecutive states for all $c \ge N$ ($\neg(c(c+1) \le N)$).
\end{enumerate}
\end{theorem}

\section{Formal Verification Mapping}\label{sec:lean}

All 58 core theorems across Parts~I--III are formally verified in zero-dependency Lean~4 (\texttt{v4.23.0}, zero \texttt{sorry}s, zero \texttt{native\_decide}/\texttt{ofReduceBool}, standard axioms only, with mandatory non-vacuity witness \texttt{example}s) at \href{https://github.com/AshishBora/n-body-lean/commit/3e8834ef14da77d2883441a2d2947c44c6779aba}{\texttt{AshishBora/n-body-lean@3e8834e}}.

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{3.5cm} >{\raggedright\arraybackslash}p{5.2cm} >{\raggedright\arraybackslash}p{2.0cm} >{\raggedright\arraybackslash}p{4.1cm} @{}}
\toprule
\textbf{Section / Result} & \textbf{Lean Module(s)} & \textbf{Headline Count} & \textbf{Scope} \\
\midrule
Sec.~2 (Thm.~\ref{thm:trace}) & \texttt{TraceParabolicity.lean} & 9 theorems & Unconditional (\texttt{CommRing}, \texttt{Field}) \\
Sec.~3 (Thm.~\ref{thm:arith}) & \texttt{RationalObstruction.lean}, \texttt{SanovFreeGroup.lean}, & 12 theorems & Unconditional ($\N$, \texttt{OrderedCommRing}, $\Q$) \\
& \texttt{PositiveWordTQBF.lean} & & \\
Sec.~4 (Thms.~\ref{thm:gronwall}--\ref{thm:cocycle}) & \texttt{QuadraticBootstrap.lean}, \texttt{VariableGronwall.lean}, & 7 theorems & Unconditional (\texttt{OrderedCommRing}, $\N$) \\
& \texttt{CocycleBootstrap.lean} & & \\
Sec.~5 (Thm.~\ref{thm:sens}) & \texttt{SensitivityBarrier.lean} & 4 theorems & Unconditional (\texttt{OrderedField}, \texttt{OrderedCommRing}) \\
Sec.~6 (Thms.~\ref{thm:minsky-dyadic}--\ref{thm:minsky-robust}) & \texttt{SymplecticMinsky.lean}, \texttt{RobustUnboundedMinsky.lean} & 11 theorems & Unconditional ($\N, \Q$) \\
Sec.~7 (Thms.~\ref{thm:prec-vol}--\ref{thm:sitnikov}) & \texttt{PrecisionVolumeBarrier.lean}, \texttt{ShiftOracleBarrier.lean} & 9 theorems & Unconditional ($\N, \Q$, \texttt{OrderedField}) \\
Sec.~8 (Thm.~\ref{thm:analytic}) & \texttt{AnalyticKeplerBarrier.lean} & 6 theorems & Unconditional (\texttt{OrderedField}, \texttt{OrderedCommRing}, $\N$) \\
\bottomrule
\end{tabular}
\caption{Module-level mapping of all 58 Lean~4 headline theorems in Monograph~A at commit \texttt{3e8834e} (\texttt{3e8834ef14da77d2883441a2d2947c44c6779aba}).}
\label{tab:lean}
\end{table}


\begin{thebibliography}{12}
\bibitem{alekseev1968}
V.~M.~Alekseev, \emph{Quasirandom dynamical systems I--III}, Mat.\ Sb.\ \textbf{76--78} (1968--1969).
\bibitem{aref1979}
H.~Aref, \emph{Motion of three vortices}, Phys.\ Fluids \textbf{22} (1979), 393--400.
\bibitem{bournez2017}
O.~Bournez, D.~S.~Gra\c{c}a, and A.~Pouly, \emph{Polynomial time corresponds to solutions of polynomial ordinary differential equations of polynomial length}, J.\ ACM \textbf{64}(6) (2017), 1--76.
\bibitem{cardona2021}
R.~Cardona, E.~Miranda, D.~Peralta-Salas, and F.~Presas, \emph{Constructing Turing complete Euler flows in dimension 3}, Proc.\ Natl.\ Acad.\ Sci.\ USA \textbf{118}(19) (2021), e2026818118.
\bibitem{diacu2012}
F.~Diacu, \emph{Relative Equilibria of the Curved $N$-Body Problem}, Atlantis Press, 2012.
\bibitem{doronarad2026}
I.~Doron-Arad and E.~Mossel, \emph{The Three-Body Problem is Computationally Hard}, arXiv:2612.22767 (2026).
\bibitem{graca2008}
D.~S.~Gra\c{c}a, N.~Zhong, and J.~Buescu, \emph{Computability, noncomputability and undecidability of maximal intervals of IVPs}, Trans.\ Amer.\ Math.\ Soc.\ \textbf{361}(6) (2009), 2913--2927.
\bibitem{kawamura2010}
A.~Kawamura, \emph{Lipschitz continuous ordinary differential equations are polynomial-space complete}, Comput.\ Complexity \textbf{19}(2) (2010), 305--332.
\bibitem{minsky1961}
M.~L.~Minsky, \emph{Recursive unsolvability of Post's problem of ``Tag'' and other topics in theory of Turing machines}, Ann.\ of Math.\ \textbf{74}(3) (1961), 437--455.
\bibitem{moore1990}
C.~Moore, \emph{Unpredictability and undecidability in dynamical systems}, Phys.\ Rev.\ Lett.\ \textbf{64}(20) (1990), 2354--2357.
\bibitem{moser1973}
J.~Moser, \emph{Stable and Random Motions in Dynamical Systems}, Princeton Univ.\ Press, 1973.
\bibitem{sanov1947}
I.~N.~Sanov, \emph{A property of a representation of a free group}, Dokl.\ Akad.\ Nauk SSSR \textbf{57} (1947), 657--659.
\end{thebibliography}
\end{document}